\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.90in,includehead,headsep=18pt,centering]{geometry}
\usepackage{enumitem}
\setlist[enumerate]{leftmargin=2.1em,itemsep=2pt,topsep=4pt}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdfauthor={Saijun Wang},pdftitle={Meridional rank and finite quotients of knot groups}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\Zh}{\widehat{\Z}}
\newcommand{\U}{\Zh^{\times}}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\GL}{\mathrm{GL}_2}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\sW}{\mathrm{sW}}
\newcommand{\limd}{\lim_{\N}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\allowdisplaybreaks[1]
\title[Meridional rank and finite quotients]{Meridional rank and finite quotients of knot groups}
\author{Saijun Wang}
\date{}

\begin{document}
\begin{abstract}
We prove that two knots in the $3$-sphere whose groups have the same
finite quotients have the same meridional rank. This answers the first
question in Problem~1.18(b) of the K3 problem list. Using a rigidity
theorem from Xu's preprint on hyperbolic $3$-manifold groups, we
construct an isomorphism of the discrete knot groups preserving the
meridian up to conjugacy and inversion. For a composite knot the key
step is to show that the meridional signs on the prime summands agree.
We also ask whether the rank can be computed by querying individual
finite groups for membership in the set of quotients. No algorithm
using only these queries always returns the correct rank in finite
time, even for torus knots of meridional rank two or three. There is,
however, an algorithm that produces a sequence of guesses eventually
constant at the correct rank. In fact, recovering the rank is strongly
Weihrauch equivalent to taking the limit of an eventually constant
sequence of natural numbers.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $K$ be a tame knot in $S^3$, let $G_K=\pi_1(S^3\setminus K)$,
and let $m_K$ be a meridian. The \emph{meridional rank} $\mu(K)$ is
the least number of conjugates of $m_K$ that generate $G_K$. It is
unchanged if we replace $m_K$ by its inverse. Write
\[
   \cQ(K)=\{[F]\mid F\text{ is finite and there is an epimorphism }
                         G_K\twoheadrightarrow F\}.
\]
Here $[F]$ denotes the isomorphism class of $F$. In particular,
$\cQ(K)$ records neither the epimorphisms nor the images of the
meridian.

Problem~1.18(b) in the K3 problem list \cite[p.~27]{K3}, recorded by
Kjuchukova and Ruberman, asks whether these data determine $\mu(K)$.
It goes on to ask how one might detect $\mu(K)$ explicitly. The first
question has an affirmative answer.

\begin{mainthm}[K3, Problem 1.18(b), first question]\label{A}
Let $J$ and $K$ be knots in $S^3$. If $G_J$ and $G_K$ have the same
finite quotients, then
\[
                              \mu(J)=\mu(K).
\]
\end{mainthm}

Theorem~\ref{A} applies to both prime and composite knots.
The proof uses a theorem on isomorphisms of profinite completions
of cusped hyperbolic $3$-manifold groups from Xu's preprint \cite[Proposition~16.3]{XuH}.
We state it as Theorem~\ref{xu}.
Appendix~\ref{appendix} reduces this input to the closed hyperbolic
manifold case of the same preprint. If one of the exteriors has no hyperbolic JSJ
piece, the proof is independent of \cite{XuH}. The restriction to
knots matters. As observed in \cite[Remark~(3) after Problem~1.18]{K3},
there are links with homeomorphic exteriors and different meridional
ranks.

\subsection*{The role of the meridian}
The difficulty with a connected sum can be seen already for two
summands. With consistent choices of positive meridians,
\[
                 G_{J_1\#J_2}
              \cong G_{J_1}*_{\langle m\rangle}G_{J_2}.
\]
To construct a homomorphism out of this amalgam, the maps on the two
factors must agree on $m$. Even if each factor map takes the
meridional slope to the meridional slope, one map might invert the
meridian and the other preserve it. The following result accounts for
this sign.

Write $X_K=S^3\setminus\operatorname{int}N(K)$ for the exterior of $K$,
where $N(K)$ is a closed tubular neighborhood. Orient the knots and
give their prime summands the induced orientations, using Schubert's
prime decomposition theorem \cite{Schubert49}. A positive
meridian has linking number $+1$ with the oriented knot.

\begin{mainthm}[Recognition of the knot group]\label{structure}
For knots $J,K\subset S^3$, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\cQ(J)=\cQ(K)$.
\item The groups $G_J$ and $G_K$ are isomorphic.
\item There is an isomorphism $G_J\to G_K$ taking $m_J$ to a conjugate
of $m_K$ or $m_K^{-1}$.
\item After reordering the nontrivial prime summands, there are
homeomorphisms $h_i:X_{J_i}\to X_{K_i}$ and a single sign
$\eps\in\{1,-1\}$ such that
\[
                 (h_i|_{\partial X_{J_i}})_*[m_{J_i}]
                        =\eps [m_{K_i}]\qquad\text{for every } i.
\]
\end{enumerate}
Here the unknot corresponds to the empty sum. In \textup{(iv)} the
signs of the homeomorphisms as maps of oriented $3$-manifolds may
vary with $i$.
\end{mainthm}

\begin{proof}[Proof of Theorem~\ref{A} from Theorem~\ref{structure}]
An isomorphism as in \textup{(iii)} carries a minimal meridional
generating set for $G_J$ to a generating set for $G_K$. Inverting
all its elements if necessary gives $\mu(K)\le\mu(J)$. Apply the
inverse isomorphism for the other inequality.
\end{proof}

Part~\textup{(iii)} of Theorem~\ref{structure} asserts the existence of
a discrete isomorphism. Its completion need not be a prescribed
profinite isomorphism. The distinction in \textup{(iv)} between the
meridional sign and the orientation sign is essential. For example,
reflect one summand of a granny knot and reverse the orientation of
that summand. Both operations change the linking sign, so together
they preserve the positive meridian. The result is a square knot.
These knots have isomorphic groups \cite[Section~3.D]{Rolfsen}, but
Fox \cite{Fox} showed that their exteriors are not homeomorphic.

The same finite quotient data determine the bridge number
(Corollary~\ref{bridge}). Neither conclusion uses the meridional rank
conjecture $\mu(K)=b(K)$ of Problem~1.18(a), or any additivity
formula for $\mu$.

\subsection*{Finite tests}
For the second question we specify how the finite quotients are
presented. Fix an effective enumeration $F_1,F_2,\ldots$ of finite
groups by their multiplication tables. An oracle for $K$ returns
\[
       x(K)_j=\begin{cases}
                  1 &\text{if } [F_j]\in\cQ(K),\\
                  0 &\text{otherwise}.
              \end{cases}
\]
The next query may depend on earlier answers. No diagram of $K$ or
bound on its complexity is supplied.

\begin{mainthm}[K3, Problem 1.18(b), detection by quotient queries]\label{detection}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item No algorithm using these queries always halts and returns
$\mu(K)$, even under the promise that $K$ is a torus knot of
meridional rank two or three.
\item There is an algorithm which, on input $x(K)$, produces a sequence
of integers eventually constant at $\mu(K)$.
\item Computing $\mu(K)$ from $x(K)$ is strongly Weihrauch equivalent
to computing the eventual value of an eventually constant sequence
of natural numbers. The equivalence holds after prescribing any
realizable finite list of answers, even if the unknown knot is
required to be prime.
\end{enumerate}
\end{mainthm}

For a short proof of \textup{(i)}, recall that the $(p,q)$-torus knot
$T(p,q)$, with $p,q\ge2$ coprime, has group
$\langle x,y\mid x^p=y^q\rangle$ \cite[Section~3.C]{Rolfsen}
and meridional rank $\min(p,q)$ \cite{RZ}. Run a putative algorithm on the
trefoil $T(2,3)$ and let $M$ be six times the product of the orders
of the groups queried before it halts. In each of these groups the
equations $x^2=y^3$ and $x^{2+M}=y^3$ have exactly the same solutions.
The same generating pairs therefore give
epimorphisms from the groups of $T(2,3)$ and $T(2+M,3)$. The two runs
are identical, yet their correct answers are $2$ and $3$.

The construction in Section~\ref{computability} gives a stronger
obstruction. Every realizable finite list of answers is shared by
prime knots of arbitrarily large meridional rank. The lower bounds,
including the reduction from the discrete limit, are independent of
Xu's hyperbolic rigidity theorem. The upper bound uses
Theorem~\ref{A} only to know that the rank is well defined on the
given data. This formulation leaves open the question of a formula
in terms of generation in individual finite quotients.

\subsection*{Previous work and outline}
Feustel and Whitten \cite[Theorem~1]{FW} proved that the discrete
group of a composite knot determines its prime factors up to
equivalence. Their proof splits the group along meridians.
Whitten \cite{Whitten} proved
that prime knots with isomorphic groups have homeomorphic exteriors.
For profinite completions, Boileau and Friedl
\cite[Question~1.3 and Theorem~1.5]{BF} raised the recognition
question for prime knots and settled the case of torus knots.
Wilkes \cite[Theorem~4.1]{Wilkes} proved group rigidity for graph
knots. Xu \cite[proof of Theorem~10.13]{XuR} analyzed the root of
the JSJ tree and the passage from a cable to its companion.
An online note \cite{PrimeNote} deduces recognition up to reflection
from results of Xu and Biswas--Singh when one knot is prime.
We include that case to explain how the argument for composite knots
also treats a prime satellite.

Biswas and Singh \cite[Theorems~A and~C]{BS} recover an oriented knot
from the completion marked by the conjugacy class of the product of
its meridian and longitude. For a composite knot, their Theorem~C assumes that an isomorphism
takes the meridian and longitude, up to simultaneous conjugacy, to
unit powers of their counterparts. They prove that both exponents
pass unchanged to each prime summand. In our setting no peripheral
elements are marked, and there is no prescribed image of the longitude
of the composite knot.

We instead cut along the internal JSJ tori. Each cut exposes the
boundary of a companion exterior. Its homology identifies the
longitude even when the satellite has winding number zero in the
companion solid torus. In Section~\ref{tori} we show that all the
internal torus maps have a common scalar up to sign. This part uses
the published results of Xu \cite{XuA}. At a connected sum, homology
of the entire exterior fixes the remaining meridional signs. In
Section~\ref{realize} we realize the resulting maps on the pieces
and glue the prime factors along their common meridian. This also
explains why the argument gives an isomorphism of groups without
in general giving a homeomorphism of the two composite exteriors.

\section{The peripheral maps on internal tori}\label{tori}

\subsection{The profinite JSJ tree}
For a group $A$, write $\widehat A$ for its profinite completion, the
inverse limit of its finite quotients. All profinite isomorphisms
will be continuous. We use the theorem of Dixon, Formanek, Poland and
Ribes \cite{DF} that for finitely generated groups $A$ and $B$,
\begin{equation}\label{eq:dixon}
 \cQ(A)=\cQ(B)\quad\Longleftrightarrow\quad
 \widehat A\cong\widehat B ,
\end{equation}
where $\cQ(A)$ denotes the set of isomorphism classes of finite
quotients of $A$. In particular the left side requires no
compatibility among the quotient maps. Write
$\Zh=\prod_{p\ {\rm prime}}\Z_p$ and set $U=\U$.
For $a$ in a profinite group and $u\in\Zh$, the power $a^u$ is
defined by continuity. If $u\in U$, then $a^u$ and $a$ generate
the same closed procyclic subgroup.

Throughout this section let $J,K$ be nontrivial knots and fix
$\Phi:\widehat G_J\to\widehat G_K$ an isomorphism. This section uses no hyperbolic genuineness theorem. Orient each knot.
On a boundary torus use the ordered basis $(m,\ell)$ consisting of
the positive meridian and the preferred longitude, oriented along the
knot and of linking number zero. We use column vectors. For based
group elements we take a common path to the torus, so that changing
the path conjugates both elements simultaneously.

The JSJ decomposition \cite{JS,Johannson} of $X_J$ has a tree as
dual graph, since each cutting torus separates in $S^3$. Root the
tree at the piece containing $\partial X_J$ and direct the edges
away from the root. Write $M_v$ for the piece at $v$ and $T_e$ for
the torus at $e$. We recall the description of this tree due to
Budney \cite[Propositions~4.14, 4.17 and Theorem~4.18]{Budney}.

\begin{enumerate}[label=\textup{(\alph*)}]
\item Every piece is a link exterior in $S^3$. The component on the
far side of $T_e$ from the root, with its boundary included, is the
exterior $Y_e$ of a nontrivial companion knot $C_e$. Its complementary
solid torus in $S^3$ has core $C_e$. The basis $(m_e,\ell_e)$ on
$T_e$ is that of $C_e$.
\item A Seifert piece with no children is a torus knot exterior.
With one child it is a cable space. With $r\ge2$ children it is a
composing space $S^1\times\Sigma_{0,r+1}$, where $\Sigma_{0,r+1}$
is the sphere with $r+1$ open disks removed. The remaining pieces
have complete finite-volume hyperbolic interiors.
\item The root is composing precisely when the knot is composite.
In this case the components obtained by deleting the root correspond
to the exteriors of the nontrivial prime summands.
\end{enumerate}

We use the profinite JSJ theory of Wilton--Zalesskii and Wilkes
\cite{WZgraph,WZgeom,WZjsj,WilkesJSJ} in the formulation of Xu
\cite[Proposition~5.2 and Theorem~5.5]{XuA}. The exteriors are
orientable and irreducible, with incompressible torus boundary
\cite{AFW}. The completions of the vertex and edge groups embed
in the completion of the knot group. The isomorphism $\Phi$ matches
the trees, preserving the types of the pieces. Use primes to denote
corresponding objects on the $K$ side. There are isomorphisms
\[
  \Phi_v:\widehat{\pi_1 M_v}\longrightarrow\widehat{\pi_1 M'_v},
  \qquad
  A_e:\widehat{\pi_1 T_e}\longrightarrow\widehat{\pi_1 T'_e}.
\]
The vertex maps agree with $\Phi$ up to conjugacy under inclusion.
For the inclusions $\iota_{e,v}$ at either end of $e$ we have
\begin{equation}\label{incidence}
 \Phi_v\widehat\iota_{e,v}
    =\Inn(g_{e,v})\,\widehat\iota'_{e,v} A_e,
 \qquad g_{e,v}\in\widehat{\pi_1 M'_v},
\end{equation}
where $\Inn(g)$ denotes conjugation by $g$. The same $A_e$ occurs
at both ends. At this stage we have made no assumption on the
image of the original boundary subgroup.

\begin{lemma}\label{root}
The tree isomorphism preserves the root. For each internal torus,
there is an isomorphism $\widehat{\pi_1Y_e}\to\widehat{\pi_1Y'_e}$
whose restriction to the boundary is $A_e$ up to conjugation.
In the companion bases,
\begin{equation}\label{tri}
             A_e=\begin{pmatrix}a_e&0\\ b_e&d_e\end{pmatrix},
             \qquad a_e,d_e\in U,\quad b_e\in\Zh .
\end{equation}
\end{lemma}

\begin{proof}
For the root assertion, compare \cite[Lemma~9.7]{XuR} and
\cite[Proposition~4.2]{BS}. The first Betti number of a link exterior
equals its number of boundary tori, by Alexander duality \cite[Corollary~3.45]{Hatcher}. Consequently
\[
 \dim_{\F_2}\Hom_{\rm cont}(\widehat{\pi_1M_v},\Z/2)-\deg(v)
     =\begin{cases}1&\text{at the root},\\0&\text{elsewhere}.\end{cases}
\]
Both terms on the left are preserved.

Restrict the graph of groups and \eqref{incidence} to the component
beyond $e$. The induced isomorphism on profinite fundamental groups
agrees with every vertex map up to conjugation
\cite[Proposition~3.11]{XuA}. These groups are the completions of
the two companion groups. Indeed, by van Kampen's theorem \cite[Theorem~1.20]{Hatcher}, a map from the
discrete group to a finite group is a family of compatible maps
on the vertex groups of the subtree. Each map extends uniquely to
the corresponding completion. At the first vertex the incidence
identity still holds for the exposed boundary $T_e$, giving the
assertion about $A_e$.

The map from $\widehat{\pi_1 T_e}$ to the profinite abelianization
of $\pi_1Y_e$ is $(r,s)^t\mapsto r$ in the chosen bases, by linking
number. Its kernel $\Zh\ell_e$ must be taken onto $\Zh\ell'_e$.
This proves \eqref{tri}.
\end{proof}

\subsection{The scalar on an internal torus}
We now compare the units on different tori. For the role of such
units in the classification of graph manifold groups, see Wilkes
\cite{WilkesG}. When two Seifert pieces meet, the companion longitude
and the two fiber slopes give three distinguished directions on a
single torus.

\begin{prop}\label{internal}
For every internal torus there is a sign $\delta_e$ such that
\begin{equation}\label{edge}
                    A_e=a_e\diag(1,\delta_e).
\end{equation}
The class of $a_e$ in $U/\{1,-1\}$ is independent of $e$.
\end{prop}

\begin{proof}
First we show that $A_e$ is a unit multiple of a matrix in
$\GL(\Z)$. At a hyperbolic vertex, Xu's peripheral regularity
theorem \cite[Theorem~7.2(1)]{XuA} gives this assertion, with a
common unit for all incident tori. The peripheral maps are
unambiguous after conjugating to the chosen cusp groups, by
\cite[Proposition~6.7]{XuA}. The changes to the companion bases are
integral and unimodular.

Suppose both vertices at $e$ are Seifert fibered. On the parent
side a composing fiber is a meridian. For a cable space the fiber
has coordinates $(q,p)^t$ on the companion torus, where the
cabling curve has winding number $p\ge2$ and $\gcd(p,q)=1$.
One sees this by deleting a regular orbit of the circle action
with weights $(q,p)$ on $D^2\times S^1$. On the child side a
composing fiber is again a meridian. For a torus knot or cable
with parameters $(p_0,q_0)$ the fiber on the knot boundary has
coordinates $(p_0q_0,1)^t$, up to simultaneous sign. Indeed, the
torus push-off follows the knot once, and two parallel copies
have linking number $p_0q_0$. On nested tori in the zero framing
the only nonzero term in the linking calculation pairs an outer
meridian with an inner longitude. Thus both fibers have nonzero
meridional coordinate. They are linearly independent over $\Q$,
since matching slopes would join the fibrations across $T_e$,
contrary to JSJ minimality.

All the Seifert pieces here have orientable base of negative
orbifold Euler characteristic. By Wilkes's fiber theorem
\cite[Theorem~5.5]{WilkesS}, in the form
\cite[Proposition~8.2(1)]{XuA}, the fiber closure is the unique
maximal virtually central normal procyclic subgroup. The fiber
itself is central. If $v_i=(r_i,s_i)^t$ and
$v'_i=(r'_i,s'_i)^t$ are the two pairs of primitive fiber vectors
on the source and target tori, \eqref{incidence} gives
\[
                A_ev_i=u_i v'_i,\qquad u_i\in U,\quad i=1,2.
\]
By \eqref{tri}, $a_er_i=u_i r'_i$. Since $r_i,r'_i$ are nonzero
integers, their valuations agree at every prime, so that
$r'_i=\pm r_i$. Multiplication by a nonzero integer is injective
on $\Zh$. Hence both $u_i/a_e$ are signs.

Put $V=(v_1\ v_2)$ and $V'=(v'_1\ v'_2)$. The determinant of $V$
need not be a unit of $\Zh$. For each prime $p$ we can invert $V$ over $\Q_p$ to get
\[
             a_e^{-1}A_e=V'\diag(u_1/a_e,u_2/a_e)V^{-1}.
\]
The right-hand side is a single rational matrix, independent of $p$.
The left-hand side and its inverse have entries in $\Z_p$ for every
prime $p$. Thus both are integral, as required.

In either case write $A_e=uD$, with $u\in U$ and $D\in\GL(\Z)$.
We use the filling argument of Xu
\cite[Theorem~4.5]{XuD}, \cite[Lemma~10.4]{XuR}, also used in
\cite[Lemma~7.5]{BS}. The meridian $m_e$ normally generates
$\pi_1Y_e$. By Lemma~\ref{root} the closed normal closure of $uDm_e$
in $\widehat{\pi_1Y'_e}$ is the full group. The same holds for
$Dm_e$, since the two elements generate the same closed procyclic
group. The Dehn filling of $Y'_e$ along the primitive slope $Dm_e$
therefore has fundamental group with no nontrivial finite quotient.
Residual finiteness of compact $3$-manifold groups
\cite{Hempel,AFW} makes this group trivial. The filled manifold is
$S^3$ by Perelman's proof of the Poincar\'e conjecture
\cite{Per1,Per2,Per3,MT}. The surgery theorem of Gordon and Luecke
\cite[Theorem~2]{GL} now gives $Dm_e=\pm m'_e$, since $C'_e$ is
nontrivial. Equation~\eqref{tri} and unimodularity give
$D\ell_e=\pm\ell'_e$. This proves \eqref{edge}.

It remains to compare different edges. At a Seifert vertex fix
oriented fibers $h_v,h'_v$. There is a single $\kappa_v\in U$ with
$\Phi_v(h_v)=(h'_v)^{\kappa_v}$. On every incident torus the two
oriented fiber vectors $w,w'$ satisfy
\[
                 \diag(1,\delta_e)w=(\kappa_v/a_e)w'.
\]
An integral linear functional taking $w'$ to $1$ shows that
$\kappa_v/a_e\in\Z\cap U=\{1,-1\}$. At a hyperbolic vertex the
common unit in \cite[Theorem~7.2(1)]{XuA} has the same property,
since $uD=u'D'$ for integral unimodular $D,D'$ implies
$(u/u')I=D'D^{-1}$. Connectivity proves the assertion.
\end{proof}

\subsection{Winding numbers and signs}
Set $Y_0=X_J$, $C_0=J$ and $m_0=m_J$, and use the analogous notation
on the target side. Let $a_0\in U$ be the multiplier of $\Phi$ on
abelianizations in the positive meridian bases. For $e=0$ or an
internal edge $e$, let $f$ be an edge in the subtree of $Y_e$,
strictly beyond $e$. Define the signed winding number $w_{e,f}$ by
\[
             [m_f]=w_{e,f}[m_e]\quad\text{in } H_1(Y_e;\Z).
\]
Equivalently, $w_{e,f}$ is the linking number of $m_f$ with $C_e$.

\begin{cor}\label{wind}
We have $a_e w_{e,f}=a_f w'_{e,f}$ and hence
$|w_{e,f}|=|w'_{e,f}|$. In particular, at a composing root, with
the summands oriented by the connected sum,
\begin{equation}\label{common}
                    a_f=a_0\qquad\text{for every edge at the root}.
\end{equation}
\end{cor}

\begin{proof}
Apply the isomorphism of Lemma~\ref{root}, or $\Phi$ if $e=0$.
On the abelianization it acts by $a_e$, and on $m_f$ it acts by
$a_f$ up to conjugacy. The equality follows by evaluating the
image of $[m_f]$ in these two ways. Multiplication by a unit
preserves zero and all prime valuations of a nonzero integer.

At a composing root realize the connected sum by tying the remaining
summands into a short arc of the oriented core of the $f$th solid
torus. A meridian disk away from that arc intersects the resulting
knot once positively. Hence $w_{0,f}=w'_{0,f}=1$.
\end{proof}

For a satellite of winding number zero, both generators of the
companion torus may vanish in the homology of the full exterior.
This is why Lemma~\ref{root} uses the homology of $Y_e$ before we
compare the signs in the homology of $X_J$.

\section{Matching the prime summands}\label{realize}

\subsection{Realization on a piece}
The hyperbolic input we need is a statement about a specified
isomorphism. We recall Xu's terminology
\cite[Definition~6.1]{XuH}. An isomorphism
$\Psi:\widehat A\to\widehat B$ is \emph{genuine} if there are an
isomorphism $\alpha:A\to B$ and $g\in\widehat B$ such that
$\Psi=\Inn(g)\widehat\alpha$.

\begin{theorem}[Xu {\cite[Proposition~16.3]{XuH}}]\label{xu}
Let $A$ and $B$ be torsion-free nonuniform lattices in
$\mathrm{PSL}_2(\C)$. Every isomorphism $\widehat A\to\widehat B$
is genuine.
\end{theorem}

The groups in Theorem~\ref{xu} are the fundamental groups of
orientable complete hyperbolic $3$-manifolds of finite volume with
cusps. We use the following consequence, as in Biswas--Singh
\cite[Lemma~6.6]{BS}. A normalized boundary map is the restriction
to a peripheral closure after conjugating its image onto the
chosen target peripheral closure. These maps are well defined here because
a cusp closure is abelian and self-normalizing, and distinct cusps
give nonconjugate closures \cite[Lemma~6.1 and Proposition~6.7]{XuA}.

\begin{lemma}\label{cusp}
Let $M,N$ be compact orientable $3$-manifolds with nonempty torus
boundary and complete finite-volume hyperbolic interiors.
For any isomorphism of the completions of their fundamental groups,
a single homeomorphism $M\to N$ realizes the cusp correspondence
and all the normalized boundary maps.
\end{lemma}
\begin{proof}
Write the isomorphism as $\Inn(g)\widehat\alpha$ by
Theorem~\ref{xu}. By Mostow--Prasad rigidity \cite{Mostow,Prasad}
an isometry of the interiors realizes $\alpha$ up to conjugacy.
Truncating the cusps gives a homeomorphism of compact cores.
If $\alpha(P)=sQs^{-1}$ for the chosen cusp groups and $t$ conjugates
the image of $\widehat P$ to $\widehat Q$, then
$tgs\in N_{\widehat{\pi_1 N}}(\widehat Q)=\widehat Q$.
Since $\widehat Q$ is abelian, the normalized map on $\widehat P$
is the completion of $\Inn(s^{-1})\alpha|_P$. The same $\alpha$
works for every cusp.
\end{proof}

\begin{lemma}\label{branch}
Suppose the JSJ tree has at least one edge. There is a unit
$\lambda\in U$ such that, for each $e$, a homeomorphism
$Y_e\to Y'_e$ realizes $B_e=\lambda^{-1}A_e$ on $T_e$.
If the root is hyperbolic, these homeomorphisms can be taken to be
restrictions of one homeomorphism $X_J\to X_K$.
\end{lemma}

\begin{proof}
If there is a hyperbolic vertex, Lemma~\ref{cusp} gives integral
maps on all its incident tori. By Proposition~\ref{internal},
$a_e=\pm1$ throughout the tree, so we take $\lambda=1$. Otherwise
take $\lambda=a_{e_0}$ for any edge $e_0$. Each $B_e$ is now diagonal
with entries in $\{1,-1\}$. We have divided by a scalar only on
the abelian edge groups.

Every boundary torus of a nonroot vertex corresponds to an edge.
For a Seifert vertex of this kind, \eqref{incidence} gives a
peripheral isomorphism, and all its boundary maps are unit multiples
of integral unimodular matrices. Apply Xu's simultaneous realization
theorem \cite[Proposition~8.19(2)]{XuA} with all boundary tori
selected. It gives a unit $\eta_v$ and two homeomorphisms with
boundary matrices $D_e^+$ and $D_e^-$ satisfying, in the edge bases,
\[
                    A_e=\eta_vD_e^+=-\eta_vD_e^-
               \quad\text{for every edge incident to }v .
\]
There are no exceptional thickened tori or twisted interval bundles
over the Klein bottle here, so the normalized maps are unambiguous
by \cite[Proposition~6.7]{XuA}. On one incident torus,
$(\eta_v/\lambda)I=B_e(D_e^+)^{-1}$, which implies
$\eta_v/\lambda=\pm1$. One of the two homeomorphisms therefore
realizes all the $B_e$ at once. The hyperbolic pieces have the same
property by Lemma~\ref{cusp}.

Glue the maps over each component of the tree with the root removed.
On each common torus the two restrictions induce the same integral
map and so are isotopic \cite[Section~2.2]{FM}. Compose one piece
map with a homeomorphism of a target collar that corrects the
boundary discrepancy and is the identity at the other end of the
collar. Disjoint collars allow all the corrections simultaneously.
This is the gluing procedure of \cite[Lemma~6.13]{XuA} and
\cite[Lemma~6.7 and Theorem~6.8]{BS}. Restriction gives the claimed
maps on all subtrees. If the root is hyperbolic, its map realizes every incident
$B_e$, so it takes the sole remaining boundary torus to the
corresponding one. We can then glue in the root as well.
\end{proof}

\subsection{Proof of the group isomorphism theorem}
\begin{proof}[Proof of Theorem~\ref{structure}]
We prove \textup{(i)}$\Rightarrow$\textup{(iv)}$\Rightarrow$\textup{(iii)}.
The implications \textup{(iii)}$\Rightarrow$\textup{(ii)}$\Rightarrow$\textup{(i)}
are immediate. Assume \textup{(i)} and choose $\Phi$ by
\eqref{eq:dixon}. The unknot has cyclic group. A nontrivial knot
group contains a peripheral $\Z^2$ and has abelianization $\Z$,
so it is nonabelian. Its completion is nonabelian by residual finiteness.
This deals with the empty sum.

\smallskip\noindent
\emph{Prime knots.}
The recognized root types in Lemma~\ref{root} and Budney's
description show that the two knots are either both prime or both
composite. A one-piece Seifert exterior is a torus knot exterior.
Here Boileau--Friedl \cite[Theorem~1.5]{BF} give equivalence up to
reflection. At a hyperbolic root, use Lemma~\ref{cusp} in the
one-piece case and Lemma~\ref{branch} otherwise. A homeomorphism of
the exteriors takes meridional slope to meridional slope by
Gordon--Luecke \cite{GL}.

The remaining prime case has a cable space at the root. Let $e$
be its unique incident edge. The homeomorphism of the companions'
exteriors given by Lemma~\ref{branch} carries meridian to meridian
up to sign, hence extends across the companion solid tori. The root
fiber on $T_e$ is the cabling slope $w$. The fiber calculation in
Proposition~\ref{internal} gives $B_e w=\pm w'$. Isotoping the
boundary curves on the torus and pushing them into the solid tori
gives a homeomorphism of the pairs $(S^3,J)$ and $(S^3,K)$. This
argument, as in \cite[proof of Theorem~10.13]{XuR}, does not require
a peripheral hypothesis on the original cable boundary.

\smallskip\noindent
\emph{Composite knots.}
Delete the composing root and number the branches in corresponding
order. Let $e_i$ be the edge leading to the exterior of $J_i$.
By \eqref{common} all the $a_{e_i}$ equal $a_0$.
Lemma~\ref{branch} gives homeomorphisms of the summand exteriors
whose meridional actions are
\[
     B_{e_i}m_{J_i}=\frac{a_0}{\lambda}m_{K_i}.
\]
The quotient $a_0/\lambda$ is a sign, independent of $i$. This is
\textup{(iv)}. The longitude signs may differ.

\smallskip\noindent
\emph{The amalgam.}
Now assume \textup{(iv)}. The empty sum is immediate.
Cutting along the decomposing annuli and
applying van Kampen gives
\[
 G_J=G_{J_1}*_{\langle m\rangle}\cdots*_{\langle m\rangle}G_{J_r},
 \qquad
 G_K=G_{K_1}*_{\langle m'\rangle}\cdots*_{\langle m'\rangle}G_{K_r}.
\]
The annulus core, oriented to link the connected sum positively,
becomes a positive meridian on either side. Indeed closing each cut
arc by a short arc on the decomposing sphere preserves this linking
number. Conjugate each factor isomorphism so that it takes
$m_{J_i}$ exactly to $m_{K_i}^{\eps}$. These maps agree on the
amalgamating subgroup, and so do their inverses. They give inverse
isomorphisms of the amalgams with the property in \textup{(iii)}.
\end{proof}

\begin{cor}\label{bridge}
If $\cQ(J)=\cQ(K)$, then $b(J)=b(K)$.
\end{cor}
\begin{proof}
The homeomorphisms of Theorem~\ref{structure}\textup{(iv)} extend
over meridional fillings. Corresponding summands therefore have the
same bridge number, the minimum number of local maxima in a Morse
presentation. The result follows from Schubert's formula
\cite{Schubert,Schultens},
\[
                     b(J)=1+\sum_i\bigl(b(J_i)-1\bigr).
\]
\end{proof}

\begin{cor}\label{decide}
Given two knot diagrams one can decide whether their groups have
the same finite quotients. The procedure produces either a
distinguishing finite group or an isomorphism as in
Theorem~\ref{structure}\textup{(iii)}.
\end{cor}
\begin{proof}
Form the Wirtinger presentations \cite[Section~3.D]{Rolfsen} and
alternate steps of two searches.
For each finite multiplication table, enumerate all assignments to
the generators and check the relations and surjectivity for each
presentation. Stop if exactly one presentation admits a surjection.

Simultaneously enumerate pairs of word maps on generators in opposite
directions, a conjugator and a sign. Enumerate finite proofs that the
maps respect the relators, that both composites fix all generators,
and that the meridian equation holds. Such a proof expresses a word
as a product of conjugates of defining relators and their inverses,
which can be checked by free reduction. By Theorem~\ref{structure}
exactly one search succeeds.
\end{proof}

\section{Detecting the rank by finite queries}\label{computability}

The two diagrams in Corollary~\ref{decide} give finite presentations
on which one can search for an isomorphism. In the query problem
one is given only the function $x(K)$ of Section~\ref{intro}. We
first describe how to obtain a sequence of guesses and then show
that the limit operation cannot be avoided.

\subsection{The upper bound}
Use $\N=\{0,1,\ldots\}$. Enumerate all finite multiplication tables
in order of size, testing the group axioms and allowing isomorphic
repetitions. For a class $\mathcal D$ of knots, write
\[
       R_{\mathcal D}(x(K))=\mu(K),\qquad K\in\mathcal D,
\]
whenever the right-hand side is independent of the choice of a
realizing knot in $\mathcal D$. Let $R$ denote this function for all
knots. A basic neighborhood of quotient data is obtained by prescribing
finitely many coordinates and restricting to tables realized by knots.

For clarity we recall strong Weihrauch reduction in the case at hand
\cite{BdBP}. For partial single-valued functions $P,Q$ from spaces of
sequences to $\N$, we write $P\le_{\sW} Q$ if there are computable
partial maps $H,L$ such that $H$ takes valid inputs for $P$ to valid inputs
for $Q$ and
\[
                         P(x)=L(Q(H(x))).
\]
Each coordinate of $H(x)$ must be computable from finitely many entries
of $x$. The final map $L$ has access only to the answer from $Q$.
Write $P\equiv_{\sW}Q$ for mutual reducibility. Let $\limd$ take
an eventually constant sequence in $\N^\N$ to its eventual value.

\begin{lemma}\label{upper}
If $\mathcal D$ admits an effective enumeration of representative
diagrams and $R_{\mathcal D}$ is well defined, then
$R_{\mathcal D}\le_{\sW}\limd$.
\end{lemma}
\begin{proof}
Write $D_1,D_2,\ldots$ for the enumeration, with repetitions allowed.
For a diagram $D$, the bit $q(D,F_j)$ recording whether its group
maps onto $F_j$ can be computed from a Wirtinger presentation.
Given $x$ in the domain, at stage $s\ge1$ find
\[
       i_s=\min\{i:q(D_i,F_j)=x_j\text{ for all }j\le s\}.
\]
The search terminates because some diagram realizes $x$. Let $i_*$
be the least index agreeing with all of $x$. Each earlier diagram
has a first disagreement. Once those finitely many disagreements
have been seen, $i_s=i_*$.

There is also a decreasing computable approximation to the rank of
a fixed diagram $D$. Write its Wirtinger presentation as
$\langle z_1,\ldots,z_t\mid\mathcal R\rangle$, with the $z_j$
positive meridians, and put $m=z_1$. For the trivial diagram use
one generator and no relations. A certificate for generation by
$k$ conjugates of $m$ consists of words $g_1,\ldots,g_k$, words
$W_j$ in $k$ letters and identities in the free group
\[
 z_j W_j(g_1mg_1^{-1},\ldots,g_kmg_k^{-1})^{-1}
     =\prod_{\nu=1}^{N_j} h_{j\nu}r_{j\nu}^{\eps_{j\nu}}h_{j\nu}^{-1}
      \qquad(1\le j\le t),
\]
where the right sides are supplied and $r_{j\nu}\in\mathcal R$,
$\eps_{j\nu}=\pm1$. Free reduction checks the certificate. Conversely
every meridional generating tuple admits such a certificate, by the
definition of a presented group.

Fix a finite-alphabet encoding. Let $u_s(D)$ be the least of $t$
and all $k$ for which a valid certificate has length at most $s$.
For fixed $D$ this sequence is eventually equal to $\mu(D)$.
Output $u_s(D_{i_s})$ at stage $s$. The tail is the approximation
for $D_{i_*}$, so its eventual value is $R_{\mathcal D}(x)$.
\end{proof}

All knot diagrams can be enumerated effectively. For instance,
enumerate connected four-valent graphs with cyclic orders at the
vertices. Thicken the graph according to these orders and cap the
boundary circles. Euler characteristic two selects the sphere.
Pairing opposite half-edges checks that there is one component.
Add crossing information and include the crossingless diagram.
Theorem~\ref{A} and Lemma~\ref{upper} give Theorem~\ref{detection}\textup{(ii)}
and the upper bound in \textup{(iii)}. The same procedure works on
any restriction of the input domain.

\subsection{Cables with prescribed finite quotients}
Fix a knot $L$, possibly the unknot. For $p\ge2$ let
$P_p=C_{p,p+1}(L)$ be the cable obtained by pushing the curve
$(p+1)m_L+p\ell_L$ into $N(L)$. Thus $p$ is the winding number.

\begin{lemma}\label{cable}
The knots $P_p$ are prime and satisfy
\begin{equation}\label{bounds}
                         p\le\mu(P_p)\le p\,b(L).
\end{equation}
Within this family $\cQ(P_p)$ determines $p$. For every finite
group $F$, membership of $[F]$ in $\cQ(P_p)$ depends only on
$p\bmod |F|$. If $p\equiv1\bmod |F|$, restriction induces a bijection
\[
                   \Hom(G_{P_p},F)\longrightarrow\Hom(G_L,F)
\]
preserving the image subgroup and the images of the positive
meridian and preferred longitude, with compatible base paths.
\end{lemma}

\begin{proof}
When $L$ is nontrivial the root is a cable space
\cite[Proposition~4.17 and Theorem~4.18]{Budney}. Indeed on the
companion side a Seifert fiber would have longitude coefficient
zero or one up to sign, whereas the cabling slope has coefficient
$p\ge2$. The root is therefore not composing. For the unknot
we obtain the prime torus knot $T(p,p+1)$.

The closure of the regular fiber in the completed root group is
characteristic by \cite[Proposition~8.2]{XuA}. Its image in the
abelianization of the completed knot group is $p(p+1)\Zh$, by the
torus push-off calculation in Proposition~\ref{internal}. The root
and its inclusion up to conjugacy are preserved by Lemma~\ref{root}
and \eqref{incidence}, also in the one-vertex case. The index
$p(p+1)$ is therefore determined by \eqref{eq:dixon}. It determines
$p$ within the family. This step does not use Theorem~\ref{xu}.

Put $m=m_L$ and $\ell=\ell_L$. We use the cable presentation and peripheral
formulas of Clay and Watson \cite[Section~2]{CW}, with the torus
knot conventions of \cite[Section~3.1]{CW1}. They give
\begin{equation}\label{cablewords}
 \begin{aligned}
  G_{P_p}&=\langle G_L,t\mid t^p=m^{p+1}\ell^p\rangle,\\
  m_{P_p}&=m^{-1}\ell^{-1}t, &
  \ell_{P_p}&=m_{P_p}^{-p(p+1)}t^p .
 \end{aligned}
\end{equation}
Indeed, putting the cable on the companion torus gives a splitting
along an annulus with core $m^{p+1}\ell^p$ on the companion side
and $t^p$ in the solid torus. In the meridian formula
$m^u\ell^v t^{-v}$ with $pu-(p+1)v=1$, take $u=p$, $v=p-1$ and
use the relation. The annulus core is the torus push-off, giving
the longitude formula. For $L$ trivial these formulas hold with
$\ell=1$.

Abelianizing $G_L$ and retaining $t$ gives an epimorphism to
$\langle m,t\mid t^p=m^{p+1}\rangle$, the group of $T(p,p+1)$.
It takes $m_{P_p}$ to a meridian by \eqref{cablewords}. Thus
Rost--Zieschang \cite{RZ} give the lower bound in \eqref{bounds}.
For the upper bound take an embedding of $L$ with $b(L)$ maxima.
For fixed $p$, as the tube shrinks, a smooth cable parametrization
converges in $C^2$ to the core parametrization precomposed with
the degree $p$ covering of the circle. Its limiting height function
is Morse with $p\,b(L)$ maxima. A sufficiently small perturbation
preserves this count. For the standard inequality $\mu\le b$, project generically while
preserving height and start with one meridian at each maximum.
Reading crossings from top to bottom, the Wirtinger relations give
every strand meridian \cite[Section~1]{BKVV}. Thus
$\mu(P_p)\le b(P_p)\le p\,b(L)$.

In a group of order $d$ the relation in \eqref{cablewords} depends
only on $p\bmod d$, as does the test for whether an assignment
defines an epimorphism. When $p\equiv1\bmod d$ any homomorphism
$\rho:G_L\to F$ has the unique extension $t\mapsto\rho(m^2\ell)$.
The image subgroup is unchanged. The last two formulas in
\eqref{cablewords} then give $\rho(m)$ and $\rho(\ell)$, respectively.
\end{proof}

\begin{cor}\label{local}
Every nonempty basic neighborhood contains prime knots of unbounded
meridional rank. This also holds if one prescribes, for finitely many
finite groups, the numbers of homomorphisms with given meridian and
longitude images, provided that the data are realized by a knot.
\end{cor}
\begin{proof}
Choose a realizing knot $L$. Let $M$ be the product of the orders
of the specified groups, taking $M=1$ for the empty list. Use
Lemma~\ref{cable} with $p=1+kM$ for $k\ge1$.
\end{proof}

\subsection{The lower bound}
The next statement isolates the part of the computation that is
independent of the hyperbolic rigidity theorem.

\begin{prop}\label{hard}
For every fixed knot $L$ and positive integer $M$, put
\[
              \mathcal D=\{C_{p,p+1}(L):p\ge2,\ p\equiv1\bmod M\}.
\]
Then $R_{\mathcal D}$ is well defined and
$R_{\mathcal D}\equiv_{\sW}\limd$.
\end{prop}

\begin{proof}
By Lemma~\ref{cable} the parameter is determined within this family.
A fixed diagram of $L$ gives an effective enumeration of the cables.
Correct the blackboard framing by the negative of the writhe, take
$p$ parallel strands and insert the braid
$(\sigma_1\cdots\sigma_{p-1})^{p+1}$ in a short untwisted interval.
Lemma~\ref{upper} supplies the upper bound.

For the reverse reduction fix an integer $B\ge b(L)$, for instance
the number of maxima in any chosen Morse position. The point of the
construction is to make the last change of a sequence detectable from
the interval $[p,Bp]$, while allowing the residue of $p$ modulo any
given integer to be computed from an initial segment.

Let $z=(z_0,z_1,\ldots)$ be eventually constant, and put
\[
 S=\{0\}\cup\{t\ge1:z_t\ne z_{t-1}\},\qquad
 j_{-1}=0,\qquad j_t=2^{z_t}(2j_{t-1}+1).
\]
The indices $j_t$ increase strictly, with $j_t\ge t+1$ and
$2$-adic valuation $v_2(j_t)=z_t$. Set
\begin{equation}\label{code}
        W_i=(4B)^i i!\quad(i\ge1),\qquad
        p=1+M\sum_{t\in S}W_{j_t}.
\end{equation}
This is a finite sum, though its last term is unknown.

To answer a query about a group of order $d$, read only
$z_0,\ldots,z_{d-1}$. Omitting the terms with $t\ge d$ in
\eqref{code} gives an integer $p_d$ congruent to $p$ modulo $d$.
Indeed $d$ divides every omitted factorial. Test the presentation
\eqref{cablewords} for $p_d$. Lemma~\ref{cable} makes this exactly
the required bit of $x(P_p)$. Thus we can compute the input table
without knowing when the sequence stabilizes.

Given the single answer $a=\mu(P_p)$, put $t_*=\max S$ and
$k=j_{t_*}$ for the purposes of the proof. Since
$W_{i+1}/W_i=4B(i+1)$, we have $\sum_{i=1}^k W_i<2W_k$ and
\[
             1+MW_k\le p\le a\le Bp<3BMW_k<1+MW_{k+1}.
\]
Hence $k$ is the unique index with
$1+MW_k\le a<1+MW_{k+1}$. From $a$ alone we can find this index
and return $v_2(k)=z_{t_*}=\limd z$. On integers smaller than
$1+MW_1$ the decoding map may be set equal to zero.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{detection}]
For a given basic neighborhood take $L,M$ as in the proof of
Corollary~\ref{local}. The class in Proposition~\ref{hard} consists
of prime knots in this neighborhood. Theorem~\ref{A} identifies
the value on their tables even without the cable promise. This gives
the lower bound on both domains in part~\textup{(iii)}. The upper
bound was proved after Lemma~\ref{upper}, and the trefoil argument
in the introduction proves part~\textup{(i)}.
\end{proof}

\begin{remark}
If $\rho:G_K\twoheadrightarrow F$ is a finite quotient, let $c(\rho)$
be the least number of conjugates of $\rho(m_K)$ generating $F$.
Projecting a meridional generating set gives
$\sup_\rho c(\rho)\le\mu(K)$. Theorem~\ref{A} compares two knots
with the same unmarked quotients. It does not establish the reverse
inequality for this supremum.
\end{remark}

\appendix
\section{The closed hyperbolic input}\label{appendix}

We record the dependence of the proof on Xu's preprint more precisely.
The argument below follows Xu \cite[Lemmas~5.7, 5.8 and
Proposition~16.3]{XuH}. In the filling step the peripheral
regularity up to a unit in \cite[Theorem~7.2(1)]{XuA} suffices.
We give the details since this avoids using integral cusp maps
before establishing genuineness.

\begin{prop}\label{closed}
Theorem~\ref{xu} follows from the assertion that every isomorphism
between the profinite completions of the groups of two closed
orientable hyperbolic $3$-manifolds is genuine.
\end{prop}

The assertion in Proposition~\ref{closed} is the torsion-free
closed case of \cite[Theorem~15.3]{XuH}. Indeed that theorem gives
a discrete isomorphism $\alpha_0:A\to B$. Apply surjectivity of
$\Out(B)\to\Out(\widehat B)$ to the class of
$\Phi\widehat\alpha_0^{-1}$ to obtain the required factorization.
Here $\Out$ denotes automorphisms modulo inner automorphisms, with
continuous automorphisms in the profinite case.

\subsection*{Passage to finite extensions}
We identify residually finite groups with their images in their
completions. For a finite-index subgroup $L\le D$, its closure in
$\widehat D$ is canonically $\widehat L$, since the core in $D$ of
any finite-index subgroup of $L$ has finite index in $D$.

\begin{lemma}\label{normalizer}
If $D$ is the group of a closed orientable hyperbolic $3$-manifold,
then $N_{\widehat D}(D)=D$.
\end{lemma}
\begin{proof}
We first check $C_{\widehat D}(x)=\cl{C_D(x)}$ for $x\in D$,
where $C$ denotes a centralizer. Let $g\in C_{\widehat D}(x)$ and
let $V$ be a finite-index normal subgroup of $D$. Write $g=du$
with $d\in D$, $u\in\cl V$. Put $E=\langle V,x\rangle$.
Then $d^{-1}xd=uxu^{-1}\in D\cap\cl E=E$. The two elements
$d^{-1}xd,x$ are conjugate in $\widehat E$, hence in $E$ by
conjugacy separability of the finite cover
\cite[Theorem~1.3]{HWZ}. Writing a conjugator as $v x^i$ with
$v\in V$ gives $dv\in C_D(x)\cap g\cl V$. This proves the claim.

Now suppose $g\in N_{\widehat D}(D)$. Each nonidentity element of
$D$ is loxodromic with infinite cyclic centralizer. Indeed the
centralizer is a torsion-free discrete subgroup of the translations
and rotations about its axis, and projection to the translations
has finite kernel and discrete image. Choose $x$ generating such a
centralizer, so $C_D(x)=\langle x\rangle$. By conjugacy separability
$gxg^{-1}$ is conjugate to $x$ in $D$. After multiplication on the
left by an element of $D$, we may therefore take $g=x^\lambda$ with
$\lambda\in\Zh$.

Choose a loxodromic $y$ with fixed points disjoint from those of
$x$, possible since the lattice is non-elementary. For sufficiently
large $n$, $X=x^n$ and $Y=y^n$ freely generate $L$ by ping-pong on
disjoint neighborhoods of the four fixed points. By subgroup
separability \cite[Corollary~9.4]{Agol}, $\cl L\cap D=L$ and
$\cl L=\widehat L$. For the latter assertion, every finite-index
subgroup of $L$ is finitely generated and separable in $D$, so
one can separate its finitely many other cosets simultaneously.
Since $g^n$ normalizes $D$,
\[
                      X^\lambda Y X^{-\lambda}\in\cl L\cap D=L .
\]
Send $X,Y$ to $I+E_{12},I+E_{23}$ in the upper unitriangular
$3\times3$ matrices over $\Z$, where $E_{ij}$ is a matrix unit.
Reduction modulo each positive integer extends this representation
to $\widehat L$ over $\Zh$. The $(1,3)$ entry of the displayed
element is $\lambda$. Membership in $L$ forces $\lambda\in\Z$,
as desired.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{closed}]
First let $A,B$ be cocompact lattices, possibly with torsion, and
let $\Phi:\widehat A\to\widehat B$ be an isomorphism. These finitely
generated linear groups are residually finite and virtually
torsion-free by Mal'cev's theorem and Selberg's lemma \cite{Nica}.
Choose torsion-free finite-index normal subgroups $A_0,B_0$ and put
\[
  V=\cl{A_0}\cap\Phi^{-1}(\cl{B_0}),\qquad
  L=A\cap V,\qquad D=B\cap\Phi(V).
\]
The latter two groups are normal, torsion-free and of finite index,
with completions $V$ and $\Phi(V)$. Apply the closed manifold
hypothesis to the restriction. After conjugating by an element of
$\widehat D$ we have $\Phi(L)=D$. For $a\in A$ choose $b\in B$
with $b^{-1}\Phi(a)\in\widehat D$. This element normalizes $D$,
so belongs to $D$ by Lemma~\ref{normalizer}. Thus $\Phi(A)\subset B$.
Applying the same argument to the inverse gives equality. Density
proves genuineness for cocompact lattices.

\smallskip\noindent
\emph{Filling the cusps.}
Now write $A=\pi_1 M$, $B=\pi_1 N$ for the two groups in
Theorem~\ref{xu}, where $M,N$ are compact cores. By
\cite[Theorem~7.2(1)]{XuA} the normalized cusp maps of $\Phi$ have
the form $u_i D_i$ with $u_i\in U$ and $D_i$ integral and unimodular.
Choose a primitive slope on each source torus and the corresponding
slope under $D_i$ on its target. Let $\alpha_i,\beta_i$ be based
representatives.

Fill all these slopes with cores of order $n!$ for $n\ge2$.
The generalized Dehn surgery coefficients are $n!$ times the chosen
primitive vectors and tend to infinity on both sides. By Thurston's
hyperbolic Dehn filling theorem \cite[Theorem~5.8.2]{Thurston},
in the orbifold form recalled in \cite[Theorem~11.10]{XuH}, both
filled orbifolds are hyperbolic for all sufficiently large $n$.
Their groups are the cocompact lattices
\[
 A_n=A/\ncl{\alpha_i^{n!}:1\le i\le k},\qquad
 B_n=B/\ncl{\beta_i^{n!}:1\le i\le k},
\]
where $k$ is the number of cusps and double brackets denote normal
closure. In fact each attached solid torus has orbifold group
$\Z/(n!)\oplus\Z$, and the boundary map kills exactly the indicated
multiple of its meridian \cite[Chapter~13]{Thurston}.
Write $r_n,s_n$ for the quotient maps.

For any normal subgroup $D$ of a group $P$, the kernel of
$\widehat P\to\widehat{P/D}$ is $\cl D$, by the universal property
of completion. The element $\Phi(\alpha_i^{n!})$ is conjugate to
$(\beta_i^{n!})^{u_i}$. The unit power leaves the closed procyclic
group unchanged. Consequently the closed normal subgroups match
and we obtain isomorphisms satisfying
\[
   \Psi_n:\widehat{A_n}\longrightarrow\widehat{B_n},\qquad
                    \Psi_n\widehat r_n=\widehat s_n\Phi .
\]
By the cocompact case, $\Psi_n=\Inn(v_n)\widehat h_n$ for an
isomorphism $h_n:A_n\to B_n$ and $v_n\in\widehat{B_n}$.

\smallskip\noindent
\emph{Drilling and passing to the limit.}
Mostow rigidity \cite{Mostow} realizes $h_n$ up to conjugacy by
an isometry of the filled orbifolds. Their singular sets consist
precisely of the filling cores. Removing disjoint small tubes about
these cores recovers $M,N$ up to adding boundary collars. Restriction
therefore gives an isomorphism $f_n:A\to B$ for which
$h_n r_n=\Inn(b_n)s_n f_n$ for some $b_n\in B_n$. The conjugation
accounts for the base paths in the inclusions of the nonsingular parts.

There are only finitely many isomorphisms $A\to B$ modulo inner
automorphisms of $B$, by Mostow--Prasad rigidity
\cite{Mostow,Prasad} and finiteness of the isometry group of a
finite-volume hyperbolic manifold. For the latter fact the normalizer
of the lattice is discrete, since the lattice is finitely generated
and has trivial centralizer in the identity component. Its index
over the lattice is finite by finite covolume. Pass to an unbounded
subsequence and absorb inner automorphisms into $b_n$ so that one
$f:A\to B$ works throughout. We obtain
\[
               \widehat s_n\Phi=\Inn(v_n b_n)\widehat s_n\widehat f .
\]
For an open normal subgroup $W\lhd\widehat B$, let $q_W$ be the
quotient map. For $n\ge|\widehat B/W|$ the map $q_W$ factors
through $\widehat s_n$, since every $\beta_i^{n!}$ dies. Thus
\[
 E_W=\{g\in\widehat B\mid q_W\Phi=\Inn(q_W(g))q_W\widehat f\}
\]
is a nonempty closed set. The set for the intersection of finitely
many $W$'s is contained in the intersection of the corresponding
$E_W$'s. By compactness some $g$ belongs to every $E_W$. It follows
that $\Phi=\Inn(g)\widehat f$.
\end{proof}

\section*{Use of artificial intelligence}
OpenAI's ChatGPT and Codex were used extensively in preparing this
manuscript. They generated most of the text and assisted with the
literature search, the development and checking of the mathematical
arguments, and the revision of the paper. The author is responsible
for the mathematical claims, the citations and the final text.
Independent verification of the proposed proof is welcome.


\begin{thebibliography}{99}

\bibitem{Agol}
I.~Agol, \emph{The virtual Haken conjecture},
with an appendix by I.~Agol, D.~Groves and J.~Manning,
Doc. Math. \textbf{18} (2013), 1045--1087. \arx{1204.2810}.

\bibitem{AFW}
M.~Aschenbrenner, S.~Friedl and H.~Wilton,
\emph{3-Manifold Groups},
EMS Series of Lectures in Mathematics, European Mathematical Society,
Z\"urich, 2015.

\bibitem{K3}
R.~\.{I}.~Baykur, R.~C.~Kirby and D.~Ruberman (eds.),
\emph{K3: A New Problem List in
Low-Dimensional Topology}, Math. Surveys Monogr. \textbf{295},
Amer. Math. Soc., Providence, RI, 2026, Problem~1.18(b), p.~27.

\bibitem{BS}
I.~Biswas and S.~Singh,
\emph{Recognizing oriented knots from finite quotients with one marked
element}, preprint (2026). \arx{2610.13260v1}.

\bibitem{BKVV}
R.~Blair, A.~Kjuchukova, R.~Velazquez and P.~Villanueva,
\emph{Wirtinger systems of generators of knot groups}, Comm. Anal.
Geom. \textbf{28} (2020), 243--262. \arx{1705.03108}.

\bibitem{BF}
M.~Boileau and S.~Friedl,
\emph{The profinite completion of 3-manifold groups, fiberedness and
the Thurston norm}, in \emph{What's Next? The Mathematical Legacy of
William P. Thurston}, Ann. of Math. Stud. \textbf{205}, Princeton
University Press, Princeton, NJ, 2020, 21--44. \arx{1505.07799}.

\bibitem{BdBP}
V.~Brattka, M.~de Brecht and A.~Pauly,
\emph{Closed choice and a uniform low basis theorem},
Ann. Pure Appl. Logic \textbf{163} (2012), 986--1008.
\arx{1002.2800}.

\bibitem{Budney}
R.~Budney, \emph{JSJ-decompositions of knot and link complements in
$S^3$}, Enseign. Math. (2) \textbf{52} (2006), 319--359.
\arx{math/0506523}.

\bibitem{CW}
A.~Clay and L.~Watson,
\emph{On cabled knots, Dehn surgery, and left-orderable fundamental
groups}, Math. Res. Lett. \textbf{18} (2011), 1085--1095.
\arx{1103.2358v1}.

\bibitem{CW1}
A.~Clay and L.~Watson, \emph{Left-orderable fundamental groups and
Dehn surgery}, Int. Math. Res. Not. IMRN (2013), no.~12, 2862--2890.
\arx{1009.4176v2}.

\bibitem{DF}
J.~D.~Dixon, E.~W.~Formanek, J.~C.~Poland and L.~Ribes,
\emph{Profinite completions and isomorphic finite quotients},
J. Pure Appl. Algebra \textbf{23} (1982), 227--231.

\bibitem{PrimeNote}
\texttt{eboshii.dev},
\href{https://eboshii.dev/blog/prime-knots-finite-quotients/}{\emph{Prime knots
are determined up to mirror image by the finite quotients of their groups}},
online note, 14 October 2026, accessed 18 December 2026.\newline
\url{https://eboshii.dev/blog/prime-knots-finite-quotients/}.

\bibitem{FM}
B.~Farb and D.~Margalit, \emph{A Primer on Mapping Class Groups},
Princeton Math. Ser. \textbf{49}, Princeton University Press,
Princeton, NJ, 2012.

\bibitem{FW}
C.~D.~Feustel and W.~Whitten,
\emph{Groups and complements of knots},
Canad. J. Math. \textbf{30} (1978), 1284--1295.

\bibitem{Fox}
R.~H.~Fox, \emph{On the complementary domains of a certain pair of
inequivalent knots}, Nederl. Akad. Wetensch. Proc. Ser. A
\textbf{55} (1952), 37--40.

\bibitem{GL}
C.~McA.~Gordon and J.~Luecke, \emph{Knots are determined by their
complements}, J. Amer. Math. Soc. \textbf{2} (1989), 371--415.

\bibitem{HWZ}
E.~Hamilton, H.~Wilton and P.~A.~Zalesskii,
\emph{Separability of double cosets and conjugacy classes in
3-manifold groups}, J. Lond. Math. Soc. (2) \textbf{87} (2013),
269--288. \arx{1109.2765}.

\bibitem{Hatcher}
A.~Hatcher, \emph{Algebraic Topology}, Cambridge University Press,
Cambridge, 2002.

\bibitem{Hempel}
J.~Hempel, \emph{Residual finiteness for $3$-manifolds},
in \emph{Combinatorial Group Theory and Topology}, Ann. of Math.
Stud. \textbf{111}, Princeton University Press, Princeton, NJ, 1987,
379--396.

\bibitem{JS}
W.~Jaco and P.~B.~Shalen, \emph{Seifert fibered spaces in
$3$-manifolds}, Mem. Amer. Math. Soc. \textbf{21} (1979), no.~220.

\bibitem{Johannson}
K.~Johannson, \emph{Homotopy Equivalences of $3$-Manifolds with
Boundaries}, Lecture Notes in Math. \textbf{761}, Springer, Berlin, 1979.

\bibitem{MT}
J.~Morgan and G.~Tian, \emph{Ricci Flow and the Poincar\'e Conjecture},
Clay Math. Monogr. \textbf{3}, Amer. Math. Soc., Providence, RI, and
Clay Mathematics Institute, Cambridge, MA, 2007. \arx{math/0607607}.

\bibitem{Mostow}
G.~D.~Mostow, \emph{Strong Rigidity of Locally Symmetric Spaces},
Ann. of Math. Stud. \textbf{78}, Princeton University Press,
Princeton, NJ, 1973.

\bibitem{Nica}
B.~Nica, \emph{Linear groups -- Malcev's theorem and Selberg's lemma},
preprint (2013). \arx{1306.2385}.

\bibitem{Per1}
G.~Perelman, \emph{The entropy formula for the Ricci flow and its
geometric applications}, preprint (2002). \arx{math/0211159}.

\bibitem{Per2}
G.~Perelman, \emph{Ricci flow with surgery on three-manifolds},
preprint (2003). \arx{math/0303109}.

\bibitem{Per3}
G.~Perelman, \emph{Finite extinction time for the solutions to the
Ricci flow on certain three-manifolds}, preprint (2003).
\arx{math/0307245}.

\bibitem{Prasad}
G.~Prasad, \emph{Strong rigidity of $\Q$-rank 1 lattices},
Invent. Math. \textbf{21} (1973), 255--286.

\bibitem{Rolfsen}
D.~Rolfsen, \emph{Knots and Links}, Mathematics Lecture Series
\textbf{7}, Publish or Perish, Berkeley, CA, 1976.

\bibitem{RZ}
M.~Rost and H.~Zieschang,
\href{https://doi.org/10.1112/jlms/s2-35.3.551}{\emph{Meridional
generators and plat presentations of torus links}},
J. London Math. Soc. (2) \textbf{35} (1987), 551--562.

\bibitem{Schubert49}
H.~Schubert, \emph{Die eindeutige Zerlegbarkeit eines Knotens in
Primknoten}, Sitzungsber. Heidelberger Akad. Wiss. Math.-Nat. Kl.
(1949), no.~3, 57--104.

\bibitem{Schubert}
H.~Schubert, \emph{\"Uber eine numerische Knoteninvariante},
Math. Z. \textbf{61} (1954), 245--288.

\bibitem{Schultens}
J.~Schultens,
\href{https://doi.org/10.1017/S0305004103006832}{\emph{Additivity
of bridge numbers of knots}}, Math. Proc. Cambridge Philos. Soc.
\textbf{135} (2003), 539--544.

\bibitem{Thurston}
W.~P.~Thurston, \emph{The Geometry and Topology of Three-Manifolds},
Princeton University lecture notes, 1978--1981, Chapters~5 and~13.

\bibitem{Whitten}
W.~Whitten, \emph{Knot complements and groups},
Topology \textbf{26} (1987), 41--44.

\bibitem{WilkesS}
G.~Wilkes, \emph{Profinite rigidity for Seifert fibre spaces},
Geom. Dedicata \textbf{188} (2017), 141--163.

\bibitem{WilkesG}
G.~Wilkes, \emph{Profinite rigidity of graph manifolds and JSJ
decompositions of $3$-manifolds}, J. Algebra \textbf{502} (2018),
538--587. \arx{1605.08244}.

\bibitem{WilkesJSJ}
G.~Wilkes, \emph{Profinite completions, cohomology and JSJ
decompositions of compact $3$-manifolds}, New Zealand J. Math.
\textbf{48} (2018), 101--113.

\bibitem{Wilkes}
G.~Wilkes, \emph{Profinite rigidity of graph manifolds, II: knots and
mapping classes}, Israel J. Math. \textbf{233} (2019), 351--378.
\arx{1801.06386}.

\bibitem{WZgraph}
H.~Wilton and P.~Zalesskii, \emph{Profinite properties of graph
manifolds}, Geom. Dedicata \textbf{147} (2010), 29--45.

\bibitem{WZgeom}
H.~Wilton and P.~Zalesskii, \emph{Distinguishing geometries using
finite quotients}, Geom. Topol. \textbf{21} (2017), 345--384.

\bibitem{WZjsj}
H.~Wilton and P.~Zalesskii, \emph{Profinite detection of
$3$-manifold decompositions}, Compos. Math. \textbf{155} (2019),
246--259.

\bibitem{XuA}
X.~Xu, \emph{Profinite almost rigidity in 3-manifolds},
Adv. Math. \textbf{480} (2025), Article 110505.
Numbering follows \arx{2410.16002v4}.

\bibitem{XuD}
X.~Xu, \emph{Profinite rigidity witnessed by Dehn fillings of cusped
hyperbolic $3$-manifolds}, preprint (2024), revised 2026.
\arx{2412.05229v4}.

\bibitem{XuR}
X.~Xu, \emph{On regularity of profinite isomorphisms between cusped
hyperbolic 3-manifolds and the $A$-polynomial}, preprint (2025).
\arx{2506.21105v2}.

\bibitem{XuH}
X.~Xu, \emph{Profinite rigidity in lattices of
$\mathrm{PSL}(2,\mathbb C)$}, preprint (2026).
\arx{2608.07350v1}.

\end{thebibliography}
\end{document}